\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,hmargin=1.1in,vmargin=1.02in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Rank Gradient and Strong Treeability},pdfauthor={Sayed Barez}}
\newtheorem{theorem}{Theorem}

\newtheorem{prop}{Proposition}[section]
\newtheorem{lem}[prop]{Lemma}

\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\RG}{RG}

\allowdisplaybreaks[1]
\title{\LARGE Rank Gradient and Strong Treeability}
\author{Sayed Barez}
\date{}
\begin{document}
\maketitle

\begin{abstract}
For each prime $p$ we construct a semidirect product of a finite-rank free group by the infinite cyclic group, generated by five elements, with two normal residual chains of successive index $p$. One rank gradient is zero and the other is positive. Every normal residual $p$-chain in this group has zero first homology gradient over $\mathbb F_p$. We also construct finitely presented hyperbolic virtually compact special groups admitting both a treeable and a non-treeable free probability-measure-preserving action. Their positive rank gradients along two normal residual $2$-chains can have arbitrarily large ratio, although their mod-two homology gradients agree. We obtain torsion-free examples and a family with treeing cost four and unbounded profinite costs. The common ingredient is a rank estimate for positive presentations whose rows have bounded overlap and expand on small sets.
\end{abstract}

\section{Introduction}

Let $G$ be an infinite finitely generated group and write $d(G)$ for its least number of generators. A
normal residual chain is a descending sequence $\mathcal N=(N_j)_{j\ge0}$ of finite-index subgroups, all
normal in $G$, with $N_0=G$ and $\bigcap_jN_j=\{1\}$. Its rank gradient is
\[
          \RG(G,\mathcal N)=\lim_{j\to\infty}
                       \frac{d(N_j)-1}{[G:N_j]} .
\]
The sequence is nonincreasing by Schreier's inequality. A $p$-chain has all its indices powers of the
prime $p$. We use
\[
 b_1(N;\mathbb F_p)=\dim_{\mathbb F_p} H_1(N;\mathbb F_p),
 \qquad
 h_p(G,\mathcal N)=\lim_{j\to\infty}\frac{b_1(N_j;\mathbb F_p)}{[G:N_j]}
\]
whenever the latter limit exists. Our examples will give the limit directly.

\begin{theorem}\label{th:free}
For every prime $p$ there exists a finitely presented group $\Gamma=F_s\rtimes\mathbb Z$ with $s$
finite, generated by five elements, and normal residual chains $\mathcal N_0,\mathcal N_1$ with every
successive index equal to $p$, such that
\[
          \RG(\Gamma,\mathcal N_0)=0
                  < \RG(\Gamma,\mathcal N_1).
\]
For every normal residual $p$-chain $\mathcal N$ in $\Gamma$ one has $h_p(\Gamma,\mathcal N)=0$.
\end{theorem}

This gives a negative answer to Abért's question on independence of the normal residual chain
\cite[Problem 1]{Abert}. Since $\Gamma$ is finitely presented, the approximation theorem of Lück
\cite{Luck} applied to $\mathcal N_0$ gives $\beta_1^{(2)}(\Gamma)=0$. Thus $\mathcal N_1$ also gives a
negative answer to Ershov and Lück \cite[Question 1.10 and Remark 1.13]{EL}. For the distinction between
rank gradient of a chain and absolute rank gradient, see \cite{DS}.

\subsection*{Treeability}
A graphing of a countable probability-measure-preserving equivalence relation is a countable family of
partial measure-preserving isomorphisms generating the relation up to null sets. Its cost is the sum of
the measures of the domains. The cost of the relation is the infimum over its graphings. A treeing is a
graphing whose graph on almost every class is a tree, counting edges with multiplicity. An action is
treeable if its orbit relation admits a treeing. A countable group is treeable if some free
probability-measure-preserving action is treeable, and strongly treeable if every such action is
treeable.

\begin{theorem}\label{th:tree}
For every $R>1$ there is a finitely presented word-hyperbolic virtually compact special group $G$ with
two normal residual chains of successive index two such that
\[
   0< r_{\rm low},\qquad r_{\rm high}>R\,r_{\rm low},
   \qquad h_2(G,\mathcal N)=r_{\rm low}
\]
for every normal residual $2$-chain $\mathcal N$, where $r_{\rm low},r_{\rm high}$ are the two rank
gradients. The group admits a free ergodic treeable action of cost $1+r_{\rm low}$. Its free profinite
action on the high chain has cost $1+r_{\rm high}$ and is not treeable.

There are also torsion-free examples with both gradients multiplied by the same finite index and with
both types of free action.
\end{theorem}

In particular, these groups answer Gaboriau's Question VI.2 \cite{Gab}. One may keep the treeing cost
equal to four while the high profinite cost tends to infinity. The two actions of a given group can be
distinguished by their costs, even when the normalized mod-two Betti numbers of all its normal residual
$2$-chains have the same limit.

\subsection*{Method}
The proof uses the graph surgery and planar diagram method of OpenAI \cite{OAI}. We allow a whole cyclic
segment of a defining word as one edge label. This permits a rank bound under a small-set expansion
condition proportional to the maximum pairwise overlap of the rows. The planar argument contracts
consecutive parallel edges between inner vertices. We give both parts of the argument in
Sections~\ref{sec:planar} and~\ref{sec:rank}.

Section~\ref{sec:walk} constructs rows by concatenating finite walks in congruence quotients of a
two-generator free group. A bound on the probability of staying in a small set gives expansion. Distinct
separating exponents control overlaps. In Section~\ref{sec:free} two centralizing generators preserve
these quotients inside a normal residual chain, while a cyclic height map supplies the zero gradient.
Sections~\ref{sec:amalgam}--\ref{sec:geometry} use the same word in an amalgam, where a measurable
choice of edges in Section~\ref{sec:actions} gives a treeing and a different profinite action has strictly larger cost.

\section{A planar lemma with bounded overlap}\label{sec:planar}

We use a version of the planar word lemma of \cite{OAI}. We call letters outside the coefficient group
\emph{exterior}. In a word with coefficients in $H$, the gap between two consecutive exterior
occurrences is the product in $H$ of all intervening coefficients. An interval matches a row if the
signed exterior letters and all internal gaps agree with those in a consecutive portion of the cyclic
row or its inverse.

\begin{lem}\label{lem:plane}

Let \(S,U\) be disjoint, let \(H\) be a group generated by \(S\), and impose relations on \(H*F(U)\) to
get \(D\) with \(H\) embedded. Suppose the relations have at least $14h$ exterior letters (letters of
\(U\)), each positive and distinct within a relation. Any two different relations may share at most $h$
exterior letters, where $h\ge1$ is an integer. Suppose a cyclically reduced word relative to \(H\) has
at least one exterior occurrence and is trivial in \(D\). Here reduction forbids cyclically neighboring
exterior occurrences with inverse letters and intervening coefficient product equal to one. Then either
the full cyclic exterior list with all intervening products agrees with a cyclic relation or inverse, or
two intervals disjoint in exterior occurrences agree, in the same sense for all their internal gaps,
with parts of cyclic relations or inverses missing at most $3h$ exterior letters each.
\end{lem}

\begin{proof}
\emph{The filling.} Write the word as a product of conjugates of relations and inverses in the free
product, with minimal number \(a\) of factors. Reduction ensures \(a>0\). Use a presentation complex for
\(H\) on \(S\) with its true relations, wedged with separate circles for \(U\). A sphere with \(a+1\)
open disks removed maps to this complex, the outer boundary reading the inverse of the word and the
other boundaries the chosen signed relations, using the orientations of the removed disks. To see this
cut on spokes from the outer to each inner boundary carrying the conjugators, then fill the remaining
identity. Conversely such a map expresses the word by that many conjugates. Only finitely many true
coefficient relations are needed at any step, and the finite parts can be triangulated and the maps made
piecewise linear.

Choose a regular point on each exterior circle away from the basepoint. Inverse images are finitely many
cooriented arcs and circles. Each arc joins opposite signed occurrences of the same exterior letter.
Regard the disks as vertices and the arcs as edges of a planar graph, omitting closed tracks. The graph
is connected. Otherwise surround a component disjoint from the outer vertex by its thin regular
neighborhood, using the boundary curve facing the outer vertex. This curve avoids all tracks, including
the closed tracks by choosing the neighborhood thin enough. Its image can be homotoped into the
coefficient complex by retracting the cut circles. The region it bounds away from the outer vertex shows
triviality in \(D\) on capping inner boundaries with relation disks. Thus the curve is trivial in \(H\).
Filling it without relation disks contradicts minimality.

An inner vertex has no loop since its occurrences have uniform sign. Two copies of the same defining
relation cannot be joined. Such a joining arc would connect opposite orientations at the same uniquely
determined occurrence. The boundary of a thin neighborhood of these two disks joined by the arc is null
in the free product, by reading inverse loops from the constant image of the arc. Refilling that
neighborhood removes both disks. Distinct inner vertices therefore share at most $h$ edges by the
overlap hypothesis.

\emph{Parallel edges.} Suppress all bigons with two inner vertices by deleting one of the two parallel
edges in each such face until no such bigon remains. Equivalently collapse each strip of consecutive
parallel edges bounding such bigons into one edge, remembering its multiplicity. Each strip has length
at most \(h\). There is no new monogon, as each deletion merely replaces one side of a neighboring face
with the other side of the bigon. An inner vertex of original degree $k$ retains degree at least
$k/h\ge14$. No outer incidence is affected, and any bigon with an outer corner and an inner corner is
unchanged, including its coefficient identity.  In particular, a remaining inner edge represents at most
$h$ original edges. Parallel edges enclosing other vertices are allowed.

In the original graph, after collapsing exterior circles, the boundary products of coefficient gaps on
complementary faces are one in \(H\). This follows by taking face disks outside a regular neighborhood
of the connected graph, or cutting along the tracks, and is unaffected by omitted closed tracks. In
particular an outer monogon was already impossible. In the graph after suppression there can still be no
monogon, since the only possible loop is at the outer vertex and the face relation there would give a
forbidden reduction. A bigon touching an inner vertex is bounded by two edges from it to the outer
vertex. Indeed the inner degree is at least seven and facial bigons between inner vertices have been
removed. The order of the two edges on the bigon and its face relation give matching exterior letters
and equality of the two gaps as elements of \(H\) when the original word is read in the prescribed
direction.

\emph{Curvature.} For each face give weight zero to outer corners and all bigon corners. At any other
inner corner, weight it \(1/3,1/2,1\) according as zero, one, or two of its bounding edges go to the
outer vertex. The sum on a face of length \(l\) is at most \(l-2\). For \(l\ge3\) and at most one outer
corner it is \(l/3\), and with at least two outer corners at most \(l-2\) corners contribute at most one
each. Repeated incidences count separately. Writing \(c(v)\) for the sum around an inner vertex, Euler's
formula now gives
\[
                    \sum_{v\text{ inner}} (2-c(v))\ge 2.
\]
A vertex with positive contribution meets the outer vertex, as otherwise its weight is at least
\(14/3\). Around it, gaps between successive edges going to the outer vertex cost zero for a bigon, one
for a single nonbigon corner, and \(1+(r-1)/3\) if they contain \(r\ge1\) inner edges. If every gap has
cost zero, the consecutive edges use the whole cyclic order at the outer vertex as well, giving the full
match. Otherwise positive contribution requires just one nonzero gap, containing at most three inner
edges. The remaining bigons give the required consecutive interval. Each such contribution is at most
one, so at least two different inner vertices provide intervals. They cannot use the same exterior
occurrence on the outer vertex, as each occurrence has only one incident arc. On restoring the parallel
strips the missing portion grows to at most $3h$ edges. No gap internal to either matching interval is
changed.
\end{proof}

\section{Rank bounds from segments of relators}\label{sec:rank}

A positive row is a word using only positive powers of the generators, written with one letter per
occurrence. Its support is the set of generators occurring in the word.

\begin{prop}\label{prop:rank}
Suppose \(D\) has \(n\) generators and positive defining rows of length at most \(L\), with distinct
letters within each row. Two distinct rows have at most \(h\ge1\) letters in common. Let $s\ge 1$ be an
integer. Suppose \(14hs<n\) and every nonempty set of at most \(s\) rows has more than \(14h\) times as
many distinct letters as rows. Then
\begin{equation}\label{eq:r1}
d(D)>\frac{s}{3(8L+1)}.
\end{equation}
\end{prop}
\begin{proof}
We take $L\ge1$ and $h$ integral.

\emph{Graph and allowed spellings.} We call each permitted edge label a \emph{token}. It is a single
signed letter, or a consecutive segment of a cyclic row or its inverse, of length at most the row
length. The empty segment is also allowed. A token counts as one edge irrespective of its length in
letters. Every subsegment of a token is a token. The value of a row segment can equally be written as
the inverse complementary segment, because the cyclic row is trivial in \(D\).

Suppose \(d=d(D)\le s/(3(8L+1))\). Choose a finite connected graph \(Y\) with oriented edges labeled by
tokens, reading inverse labels backwards, whose loop labels surject onto \(D\), of first Betti number at
most \(d\), minimizing the number of edges. Such graphs exist by writing generators on subdivided
circles joined at one point. Surjectivity is independent of basepoint by conjugacy, so there are no
leaves. Choose a basepoint \(p\) and split into arcs at \(p\) and the vertices of valence at least
three. Arc interiors consist of bivalent vertices different from \(p\). A point has no arcs, a circle
has one, and in all cases the degree sum gives at most \(3d\) arcs.

Fix a type for each edge from its chosen label. A letter type permits that particular letter with either
sign or the empty label. A row type permits all tokens in that cyclic row or its inverse. Regard a token
of length one as a row type if desired, with its row specified. Its \textbf{support of allowed labels}
then means the whole row. In either case the support of allowed labels has size at most \(L\). For each
arc, fix its direction and its original value in \(D\). Permit any new token labels of the specified
types on its edges, provided the value of the entire arc is unchanged. These choices are independent
across arcs and preserve the surjection, since based loops without backtracks traverse complete arcs.
Minimality in edge count applies also after any such choice.

\emph{A finite saturation procedure.} For an alphabet \(S\) of absorbed letters call letters outside it
exterior, counting occurrences with either sign. Initially put into \(S\) the support of allowed labels
of the first four and last four edges of each arc, taking all available edges on a shorter arc. Apply
the following rules whenever they add a new letter.

\begin{enumerate}
\item For an arc, minimize the number of exterior occurrences among its allowed spellings. If the
minimum is one, include that one letter in \(S\).

\item If a row has between one and $14h-1$ exterior letters, add all of them to \(S\).
\end{enumerate}

After the first rule acts on an arc it always has an allowed spelling with zero exterior letters, even
after enlarging \(S\). Hence the initial choices and first rule together cost at most \(3d(8L+1)\le s\)
letters. If the second rule acted on \(s\) rows, they would be distinct and their union covered by at
most \(s+(14h-1)s=14hs\) letters, contradicting expansion. The procedure terminates with \(|S|\le
s+(14h-1)(s-1)<14hs<n\). Choose a minimizing allowed spelling on each arc for this final alphabet. Thus
each arc has zero or at least two exterior occurrences, its four edges at either end use only \(S\), and
every row with any exterior letter has at least $14h$. The graph, type at each position and arc value
remained fixed throughout. In particular, no sequence of new arcs was charged during saturation.

Put \(H=\langle S\rangle\le D\) and let \(U\) be the exterior alphabet. We have
\[
 D=(H*F(U))/\langle\!\langle\text{rows having exterior letters}\rangle\!\rangle .
\]
Indeed all omitted rows hold in the actual subgroup \(H\), and all relations in this subgroup hold in
\(D\), giving inverse maps on generators. In particular \(H\) embeds.

\emph{A graph replacement.} We record the precise surgery used below. Suppose an edge path \(R=R_1 I
R_2\) in \(Y\) has the same value in \(D\) as a path of at most three tokens. Suppose \(I\) consists of
four successive distinct edges inside one arc, with distinct bivalent interior vertices away from \(p\),
that neither \(R_i\) uses these edges, and that neither meets the interior of \(I\). Add the short path
from the beginning to the end of \(R\), using a single empty token for an empty path if needed, and
delete \(I\) and its interior vertices. The bypass using \(R_1^{-1}\), the short path, and \(R_2^{-1}\)
has the old value of \(I\) and joins its old endpoints. Thus connectivity and loop surjectivity persist,
Euler characteristic is unchanged, and the number of edges drops. This contradicts minimality. The same
reasoning permits shortening any consecutive block inside a single arc whenever its value has a spelling
by strictly fewer tokens. When the replacement is empty one can contract that block, deleting a loop
instead if its endpoints coincide. Such a contraction cannot increase the first Betti number.

\emph{Linear reduction along a shortest loop.} Fix \(x\in U\) and take a shortest loop \(P\) in edge
count based at \(p\) with value \(x\) in \(D\). It has no immediate backtracks and traverses complete
arcs. We claim its expanded letter word is linearly \(H\)-reduced, meaning that consecutive exterior
occurrences cannot be inverse with intervening word trivial in \(H\).

Suppose there were such a pair. They cannot be within one token traversal because every token has
uniform sign. If they are in the same arc traversal, truncate the first token immediately before the
first occurrence and the last token immediately after the second, keeping just the prefix and suffix,
respectively. Make all intermediate tokens empty. This keeps the value of the arc, respects every type,
and strictly decreases its exterior count, a contradiction.

Otherwise the pair occurs in distinct arc traversals. The first occurrence is the last exterior
occurrence of its traversal, the second the first exterior occurrence of its own. All complete
traversals in between have zero exterior occurrences. If the second traversal is the reverse of the very
same underlying arc, the occurrences coincide as positions read in opposite directions. The subpath from
the first token through its inverse token has trivial value in \(D\), because the remaining prefix and
suffix of these two tokens are inverses and the middle cancellation is valid. This is a closed detour
and deleting it shortens \(P\).

In every other case take \(R\) from the beginning of the first token through the end of the second. Its
value is a product of at most two tokens, the unused prefix and suffix. Take \(I\) to be the final four
edges of the first arc traversal. These lie strictly after the first token by the initial absorption.
They occur nowhere else in \(R\). Indeed no intervening complete arc can be this arc, as it has an
exterior letter. If the final traversal is the same underlying arc in the same direction, it ends in
\(R\) before the final four edges because its last token in \(R\) contains an exterior letter. Bivalent
interior vertices cannot be visited without using one of the four edges. The graph replacement is a
contradiction. This proves the claim.

\emph{A relator interval cannot occur.} The word of \(P\) is unequal to \(x\) in \(H*F(U)\). Indeed its
exterior count is zero or at least two, and its linear reduction implies this count is unchanged by
free-product reduction. Cyclically \(H\)-reduce \(Px^{-1}\). At least one exterior letter remains.
Otherwise the original word is conjugate in the free product to an element of \(H\) that vanishes in
\(D\), contradicting injectivity and the inequality just proved.

Apply Lemma~\ref{lem:plane}. It gives a full cyclic match, or two intervals disjoint in exterior
occurrences matching intervals of rows or their inverses, each missing at most $3h$ exterior letters of
its row. Matching includes equality of intervening coefficient gaps in \(H\). We recall why we may take
one such interval in the original \(P\). If no cancellation occurred the only extra occurrence is the
appended letter. Otherwise the first cancellation used that letter by linear reduction, and further
cancellations only trimmed the ends of the exterior list of \(P\), leaving just one possibly altered
closing gap. At most one of the disjoint intervals uses the extra letter or crosses that gap. In a full
cyclic match delete the extra letter or cut at the altered gap. Thus there is a subpath in the expanded
letters of \(P\) from an exterior occurrence to another, matching a segment of an oriented cyclic row
\(t\) with at least \(k-3h\) exterior occurrences, where \(k\ge14h\) is the exterior count of \(t\).
These matched occurrences have distinct underlying letters. The subpath has the value of one token in
\(D\).

Let \(R\) be the edge path obtained by including the whole first and last tokens touched by this match.
Its value has a spelling by at most three tokens, obtained from the unused prefix, the matching row
segment and the unused suffix.

If the match crosses an arc junction, use the final four edges of the first arc traversal as \(I\). They
are strictly after the first token. No intervening complete traversal can use that arc, since it would
repeat a matched exterior letter. A final traversal along the same arc in reverse would repeat the last
exterior occurrence of the first traversal, because it reaches an exterior occurrence starting from the
same end. A final traversal in the same direction stops within \(R\) before the last four edges for the
same reason as in the cancellation argument. The graph replacement gives a contradiction.

We are left with a match inside a single arc traversal. Then \(R\) has at most three edges, by
minimality of the graph and the three-token spelling. Every token of a different row type or of letter
type contributes at most $h$ matched exterior letters, by the overlap bound. Every token of type \(t\)
contains at most \(k/2\) exterior letters, since otherwise exchanging it for the inverse complementary
segment decreases the exterior count on the arc without changing the arc value or the token type. Since
\[
                             k-3h>k/2+2h,
\]
there must be at least two distinct tokens of type \(t\) contributing matched exterior letters.

Choose one matched exterior occurrence in each of two such tokens in traversal order. The entire block
from the beginning of the first token through the end of the second has the value of one token. In fact,
replace the part between and including the chosen occurrences by its matching portion of \(t\), valid by
equality of all intervening coefficient gaps. The unused prefix of the first token and suffix of the
second now continue precisely this same oriented cyclic row on either end. The sign determines the
orientation, and the chosen exterior letter determines its unique position in that row. Consequently the
new word is a consecutive portion of the periodic repetition of \(t\). Removing full cyclic turns leaves
a single token of the same value. This strictly shortens the block inside an arc, the final
contradiction proving \eqref{eq:r1}.
\end{proof}

\section{Expanding rows from a word in two letters}\label{sec:walk}

Fix the prime $p$. We construct a single word and a tower of finite $p$-quotients for which the
preceding estimate is linear in the size of the quotient. The proof of Theorem~\ref{th:tree} will use
the case $p=2$.

Let \(F=\langle a,b\rangle\) be free, realized by
\[
 a=\begin{pmatrix}1&p\\0&1\end{pmatrix},\qquad b=\begin{pmatrix}1&0\\p&1\end{pmatrix}.
\]
The usual ping-pong on \(|x|>|y|\) and \(|x|<|y|\) proves freeness since $p\ge2$. Write \(V_j\) for its
images modulo \(p^j\). These groups have \(p\)-power order by the filtration of the kernel of reduction
modulo $p$. They give a compatible separating tower. The cyclic group \(B=\langle b\rangle\) is
separated from every fixed outsider eventually, since outsiders do not commute with \(b\) in \(F\).

Consider the four equally likely two-step words \(a b^\epsilon a b^\delta\) with
\(\epsilon,\delta\in\{0,1\}\). Their pairwise quotients \(u^{-1}u'\) include \(b,a^{-1}ba\). These
generate a Zariski-dense subgroup of \(\mathrm{SL}_2\) since they give two complete unipotent
one-parameter groups in its closure, with distinct invariant lines. In fact the lines form a basis in
which these are the two elementary unipotent groups. The closure of this subgroup in
\(\mathrm{SL}_2(\mathbb Z_p)\) has finite index. In that same rational basis the closure contains both
unipotent groups with parameters ranging over neighborhoods of zero in \(\mathbb Q_p\), by density of
integers in \(\mathbb Z_p\). They generate an open neighborhood of the identity. For example take
parameters in \(p^l\mathbb Z_p\) for both, \(l\ge1\). Factoring the product of upper and lower
unipotents with parameters \(x,y\) into lower, diagonal and upper gives all diagonals with first entry
\(1+xy\), hence all of \(1+p^{2l}\mathbb Z_p\). Gaussian elimination now gives openness. Thus the image
of the difference subgroup has index bounded by a constant \(C\) in every \(V_j\).

Let \(P\) average right shifts by the four words on \(\ell^2(V_j)\). By Salehi Golsefidy \cite[Theorem
1]{SG} the finite symmetric set of nonidentity differences gives an expanding family on its image
groups. The connected Zariski closure is perfect, the matrices integral, and the moduli are prime
powers. The identity
\[
 \|f\|^2-\|Pf\|^2=\frac1{32}\sum_{u,u'}\|R_u f-R_{u'}f\|^2
\]
gives a uniform gap for \(P\) on the orthogonal complement of functions constant on the right-action
orbits of the difference subgroup. A unit vector supported on \(S\) of density at most \(1/(4C)\) has
squared projection to these constants at most \(1/4\) by Cauchy--Schwarz on each orbit. Indeed each
orbit has size at least $|V_j|/C$, so its proportion in $S$ is at most $1/4$. Decomposing the vector
into the two orthogonal parts introduces no cross term for $P$, since the space of constants on the
orbits is the $1$-eigenspace of $P^*P$. Hence \(\|1_S P1_S\|\le\rho<1\) uniformly.

Choose \(k\) so large that \(\rho^{-k}>14h\) with \(h=2k+1\). When $p$ is odd also take $p\mid 2k+1$.
Concatenate all \(4^k\) strings of \(k\) two-step words. After each string insert one step \(a
b^{e}\), using a distinct integer \(e>1\) each time. Append one final \(a\), obtaining
\[
  w=a b^{e_1} a b^{e_2}\cdots a b^{e_{L-1}} a,\qquad
  L=(2k+1)4^k+1,\qquad p\nmid L,
\]
with the ordinary step exponents either zero or one. Denote the prefixes before successive \(a\)'s by
\(u_i\), \(0\le i<L\). Define
\[
  D(V_j)=\left\langle x_v\ (v\in V_j)\ \bigg|\
        \prod_{i=0}^{L-1}x_{vu_i}=1\ (v\in V_j)\right\rangle.
\]
\begin{prop}\label{prop:walk}
There is a constant $\eta>0$ such that $d(D(V_j))\ge\eta |V_j|$ for all sufficiently large $j$.
\end{prop}
\begin{proof}
Distinct rows share at most \(h\) columns for all sufficiently large \(j\). Indeed \(u_i^{-1}u_{i'}\)
for \(i<i'\) determines the separation and the consecutive exponent string in \(F\), and every string of
length \(h\) includes a unique separator. If more than \(h\) columns agreed, two matched positions would
be spaced at least \(h\) apart in the first row. Their difference forces the same positions and
orientation in the second, hence equality of the rows. This uses only finitely many inequalities in the
free group and so persists eventually. Prefixes are likewise distinct.

For a nonempty set \(T\) of rows write \(S=\bigcup_i T u_i\). If \(|S|/|V_j|\le 1/(4C)\), every
\(k\)-step walk using the two-step words has at least \(|T|\) possible initial vertices from which it
stays in \(S\). Use the occurrence of the walk in the concatenation, translating \(T\) by the prefix
preceding that occurrence. Thus
\[
 |T|\le \langle 1_S,(1_S P1_S)^k1_S\rangle\le \rho^k|S|
\]
with counting measure. In the other case \(|S|>14h|T|\) holds automatically for \(|T|\le s=\lfloor
|V_j|/(56Ch)\rfloor\). We have $14hs<|V_j|$. By Proposition~\ref{prop:rank} and \eqref{eq:r1},
\begin{equation}\label{eq:r2}
\liminf_j d(D(V_j))/|V_j|\ge
 \eta:=1/(168Ch(8L+1))>0.
\end{equation}
Any slightly smaller positive constant gives the required $\eta$.
\end{proof}

The word $w$ is not a proper power. Its cyclic word contains a run of $b$ of each separator length
exactly once. A proper power would repeat that run. Thus the centralizers in $F$ of $b$ and $w$ are
precisely their respective cyclic subgroups, by the action on the axis in the Cayley tree. Each fixed
word outside one of these subgroups stays outside its image in $V_j$ for all sufficiently large $j$, as
is seen by detecting a nontrivial commutator.

\subsection{Finite quotients and refinements}\label{sec:refine}
We record three facts used in both constructions. A free group is residually $p$. Send free generators
to $1+X_i$ in a truncated noncommutative power series ring over $\mathbb F_p$. Write a reduced word in
runs of nonzero powers, with adjacent runs on distinct generators. From a run of exponent $e$ select the
term of degree $p^{v_p(e)}$, whose coefficient is nonzero, also for negative $e$. The resulting monomial
has as many runs as the word. To obtain it every factor must contribute a positive degree, so its
coefficient cannot cancel. Truncating beyond its degree gives a finite $p$-group of units with constant
term one, using just the finitely many variables in the word.

When a normal subgroup of $p$-power index has a separating finite $p$-quotient, intersecting the
conjugates of its kernel gives a normal subgroup of the ambient group of $p$-power index that retains
this separation. The same method retains a finite list of separations by taking the product of the
quotients.

Finally, one may refine any normal residual $p$-chain to successive index $p$, keeping all terms normal
in the original group. For consecutive terms $N'\le N$, the normal subgroup $N/N'$ in the finite
$p$-group $G/N'$ contains a central subgroup of order $p$ if it is nontrivial, by the class equation.
Repeat in the quotient and take preimages. Omit repeated terms. The original sequence is cofinal in the
refined chain, so Schreier monotonicity gives the same limit.

\section{The free-by-cyclic example}\label{sec:free}

Use the word $w$ and tower $V_j$ of Section~\ref{sec:walk}. The two centralizers in the next
presentation will play different roles. In one chain they permit the prescribed quotients $V_j$ to
survive without further refinement on $F$. In the other they give a finite-rank kernel for a
homomorphism to $\mathbb Z$.

\subsection{Preserving the quotients of the free group}

Put \(B=F*\langle c\rangle\), and set
\[
  \Gamma=\langle a,b,c,t_b,t_w\mid
     [t_b,c]=[t_b,b]=[t_w,c]=[t_w,w]=1\rangle.
\]
For $y=b,w$ let $J_y=\langle y,c\rangle\le B$. The presentation gives
\[
 \Gamma\simeq F\left(\coprod_{y=b,w}B/J_y\right)\rtimes B,
\]
where $B$ acts on the basis by left translation. In fact the generator at $gJ_y$ maps to $gt_yg^{-1}$.
The commutation relations make this independent of the representative, and taking the basis elements at
the identity cosets gives the inverse.

\begin{lem}\label{lem:firsttower}
There exists a normal residual $p$-chain $(N_j)$ in $\Gamma$ whose quotient $Q_j=\Gamma/N_j$ restricts
on $F$ to precisely the marked quotient $V_j$.
\end{lem}
\begin{proof}

The quotients \(B_j=V_j*\langle c\rangle\) eventually detect every fixed nonidentity of $B$ and preserve
any fixed finite list of exclusions from the \(J_y\). Indeed, in free-product normal form membership in
\(\langle y,c\rangle\) is tested by membership of each $F$-syllable in \(\langle y\rangle\). This test
survives by the centralizer argument of Section~\ref{sec:walk}.

In \(B_j\) the retraction onto \(V_j\) has free kernel with basis \(v c v^{-1}\) for \(v\in V_j\). The
intersection of the image of \(J_y\) with that kernel is the free factor given by \(v\in\langle\bar
y\rangle\), where \(\bar y\) is the image in \(V_j\). Hence finite $p$-quotients preserve all the
required finite tests. First check the component in \(V_j\). If it lies in the indicated cyclic
subgroup, remove it and test the remaining free word against the free factor by comparing it with its
retraction in a finite $p$-quotient. More precisely use the pair consisting of the quotient and its
composite with that retraction, in which the free factor maps into the diagonal. Intersect the kernel
with its finitely many translates by \(V_j\) to retain the action. The required residual property
follows from Section~\ref{sec:refine}.

Apply these finite quotients of \(B_j\) to the semidirect product description. Preserving distinct
cosets in any chosen reduced kernel word keeps it nontrivial in the resulting finite-rank free kernel.
Another finite $p$-quotient of that kernel, made invariant under the finite acting group as above,
detects the word. This separates each fixed nonidentity of \(\Gamma\) at all sufficiently late stages
while factoring its $F$-restriction through \(V_j\). Combine witnesses for the first $j$ words of an
enumeration when available, all past witnesses and the retraction onto \(V_j\) killing \(c,t_b,t_w\).
The resulting normal residual $p$-tower \(N_j\) has quotients \(Q_j\) restricting on F to precisely
\(V_j\).
\end{proof}

\subsection{The high gradient}
Take the chain of Lemma~\ref{lem:firsttower}.

Use the right Cayley graph of $Q_j$ for the displayed generators. A positive $a$-arrow from $v$ has
label $x_v$, all other positive arrows have label one, and reverse arrows have the inverse label. On the
labels impose the relation
\[
                  \prod_{i=0}^{L-1} x_{v u_i}=1
                             \qquad(v\in Q_j).
\]
Within each left coset of $V_j$ this is exactly the presentation of $D(V_j)$. The group of labels is
therefore a free product of $[Q_j:V_j]$ copies of $D(V_j)$. Each defining relation of $\Gamma$ reads one
from every start, since in particular the $w$-paths read one. Reading loops based at the identity gives
a homomorphism from $N_j$ into this free product.

Choose one path from the identity to a representative on each right $c$-cycle and continue along
$c$-arrows to the other vertices. The path labels $h_v$ are constant on each such cycle. Closing the
$a$-arrow at $v$ yields the label $h_v x_v h_{va}^{-1}$. Thus the image together with at most
$|Q_j|/\ord_{Q_j}(c)$ additional elements generates the entire free product. By Grushko's theorem and
Proposition~\ref{prop:walk}, for all sufficiently large $j$,
\[
          \frac{d(N_j)-1}{|Q_j|}
           \ge\eta-\frac1{\operatorname{ord}_{Q_j}(c)}-\frac1{|Q_j|}.
\]
The last two terms tend to zero by residuality. In particular the rank gradient is positive.

\subsection{The cyclic height and the low gradient}
Give $c,a,t_b,t_w$ height one and $b$ height zero. The resulting epimorphism to $\mathbb Z$ splits by
$c$. In the corresponding cyclic cover collapse the $c$-line and denote the other letters at level $i$
by $A_i,B_i,T_{b,i},T_{w,i}$. Commutation with $c$ makes the two $T$ families constant. We obtain
\[
 \begin{gathered}T_b B_{i+1}=B_i T_b,\qquad T_w W_{i+1}=W_i T_w,\\
 W_i=A_i B_{i+1}^{e_1} A_{i+1}\cdots B_{i+L-1}^{e_{L-1}} A_{i+L-1}.
 \end{gathered}
\]
Eliminate all $B$ letters except \(B_0\). In the second relation the extreme $A$ indices $i$ and \(i+L\)
occur exactly once each. Solve successively outwards from \(A_0,\ldots,A_{L-1}\), using each equation
once. Every substitution is finite. This exhibits a free kernel of rank \(s=L+3\), with the extension
split by $c$. Intersect \(N_j\) with the kernel of height modulo \(p^j\). The latter group has rank at
most \(s+1\). Schreier's bound therefore gives the normalized reduced rank at most \(s/p^j\) for the
intersection. Indeed if $H_j$ is the height kernel modulo $p^j$ and $N'_j=N_j\cap H_j$, then
\[
  \frac{d(N'_j)-1}{[\Gamma:N'_j]}\le
   \frac{[H_j:N'_j]\,(d(H_j)-1)}{[\Gamma:H_j][H_j:N'_j]}
   \le\frac{s}{p^j}.
\]
Refine both chains as in Section~\ref{sec:refine}.

\subsection{Homology in every normal residual prime-power chain}
\begin{proof}[Completion of the proof of Theorem~\ref{th:free}]
Let $Q$ be any finite $p$-quotient of $\Gamma$ with kernel $N$ and put $E=\mathbb F_p^Q$ with
$(uf)(v)=f(vu)$. By Shapiro's lemma $H^1(N;\mathbb F_p)$ is the space of crossed homomorphisms $d\colon
\Gamma\to E$ modulo coboundaries. Put $e(g)=\dim\ker(g-1)=|Q|/\ord_Q(g)$, the number of cycles of $g$ on
$Q$. First arrange that $d(c)$ lies in a fixed complement of $(c-1)E$ by subtracting a coboundary. This
leaves $e(c)$ parameters. For commuting $g,h$ we have
\[
                (g-1)d(h)=(h-1)d(g).
\]
Consequently, given $d(c)$, the choices of $d(t_b)$ and $d(t_w)$ contribute at most $2e(c)$ parameters.
The choices of $d(b)$ and $d(w)$ then contribute at most $e(t_b)+e(t_w)$ more.

The coefficient of $d(a)$ in $d(w)$ is $\sum_i u_i$ in $\mathbb F_p[Q]$. Its augmentation $L$ is
nonzero, so it is a unit. Indeed the augmentation ideal of a finite $p$-group is nilpotent by induction
on the order, passing to the quotient by a central element $z$ of order $p$ and using $(z-1)^p=0$. Thus
$d(a)$ is determined, and
\[
          b_1(N;\mathbb F_p)\le 3e(c)+e(t_b)+e(t_w).
\]
All three elements have infinite order by the height map. Their orders in any normal residual chain tend
to infinity, so division by $|Q|$ gives the homology assertion.
\end{proof}

\section{An amalgam and compatible finite quotients}\label{sec:amalgam}

We now specialize Section~\ref{sec:walk} to $p=2$. Let $R>1$ be the prescribed ratio and take $\eta$
from Proposition~\ref{prop:walk}, reducing the constant in \eqref{eq:r2} if necessary.

Choose \(M\) a power of two so large that \(R/M<\eta/2\), and then \(m\) large enough that
\(m\eta>R(2+(m-1)/M)\). Let
\[
 K=\langle t\mid t^M=1\rangle,\quad A=F*(K\times\langle z\rangle),\quad
 c=wz,\quad J=\langle b,t,c\rangle,\quad G=*_{J,i=1}^m A_i,
\]
where \(z\) has infinite order and all copies use the same inclusion. The presentation uses
\(b,t,c,a_i,z_i\), with relations \(t^M=1,[t,z_i]=1,c=w(a_i,b)z_i\).

\begin{lem}\label{lem:secondtower}
There is a normal residual $2$-chain in $G$ whose restrictions to the subgroups $F_i=\langle
a_i,b\rangle$ give exactly the tower $V_j$ of marked quotients. In addition all its positive-level terms
can be taken in the kernel of $G\to K$ which kills $a_i,b,c,z_i$.
\end{lem}
\begin{proof}
\emph{Normal forms.} For \(P=F\) or \(P=V_j\), use the images \(B_P,w_P\) of \(B,w\), and set
\(W=P*\langle z\rangle=P*\langle c\rangle\), \(c=w_Pz\), \(U=B_P*\langle c\rangle\). We have
\[
 A(P)=P*(K\times\langle z\rangle)
 =\Big(*_{x\in W/\langle z\rangle}K_x\Big)\rtimes W.
\]
Each \(K_x\) is the conjugate of \(K\) by its coset representative. The presentation in either direction
follows by sending \(K\) to the factor at the identity coset and letting \(W\) permute factors. The
subgroup \(J(P)\) generated by \(B_P,t,c\) is the semidirect product using \(U\) and just those factors
indexed by its orbit. In \(F\), \(w\notin B\) by positive \(a\)-height, so eventually \(w_P\notin B_P\).
Then \(U\cap\langle z\rangle=1\) by normal form using \(z=w_P^{-1}c\). The orbit is free, proving
\(J(P)=U*K\) for these \(P\).

Every fixed nonidentity element of \(A\) survives in \(A(V_j)\) eventually by free-product normal form.
Every fixed outsider to \(J\) stays outside \(J(V_j)\) eventually. Indeed in \(W\), membership in \(U\)
is read by testing \(P\)-syllables in the \(c\)-basis for membership in \(B_P\), a test eventually
preserved for fixed words. Membership of a fixed \(g\) in \(U\langle z\rangle\) is also eventually
preserved. Test \(gz^\ell\in U\). For \(|\ell|\) exceeding the syllable length of \(g\) by two, an
unchanged syllable \(w_P^{\pm1}\notin B_P\) survives, leaving just finitely many tests. Distinct factor
indices in any fixed reduced kernel word likewise stay distinct because \(\langle z\rangle\) is a free
factor. Apply these tests in the semidirect product description.

\emph{Separation in the free product.} Now fix \(P=V_j\). Use the pro-2 topology, whose basic
neighborhoods of 1 are kernels of finite 2-quotients. The group \(W\) is residually 2, since its kernel
under killing \(c\) is free of finite rank on \(p c p^{-1}\) for \(p\in P\). Intersect conjugate kernels
of finite 2-quotients of this free subgroup. The subgroup \(U\) is closed. Its intersection with that
kernel is the free factor on \(p c p^{-1}\) with \(p\in B_P\). Test the \(P\)-component first, then
membership in this free factor by a retraction. In a residually 2 group a retract is closed, by taking
the pair of a finite quotient and its composite with the retraction. The topology on the free kernel is
full by intersecting conjugates. The other subgroup \(\langle z\rangle\) is also a retract of \(W\),
hence closed.

By Ribes and Zalesskii \cite[Theorem 3.13]{RZ}, \(U\langle z\rangle\) is closed in this topology. Indeed
finite 2-groups form an extension-closed variety, and both \(P\) and \(\mathbb Z\) have the stated
two-product property, immediately so since closed subgroups of \(\mathbb Z\) are zero and the subgroups
of 2-power index. Thus finite 2-quotients of \(W\) suffice to maintain all three tests above.

Pass to a finite 2-image \(W'\) retaining a given finite list of these tests and nonidentity
\(W\)-components. It induces a map of semidirect products whose target uses the free product of \(K\)'s
over \(W'/\langle z'\rangle\). This free product is residually 2 by folding the copies onto \(K\) with
free kernel and intersecting conjugates of separating kernels there. Its subproduct on the orbit of the
image of \(U\) is a retract. Thus both point separation and exclusion from that subproduct can be
retained in further finite 2-quotients, intersecting the finitely many translates of each kernel by
\(W'\) to preserve the action. Including the \(W'\) component proves that \(A(P)\) has finite
2-quotients preserving the required point and subgroup separations.

Given a fixed reduced word in \(G\), for all sufficiently large \(j\) we therefore have a common finite
2-quotient \(D\) of \(A(V_j)\) preserving its syllables outside the amalgamating subgroup and preserving
nonidentity when the word belongs to \(J\). The word survives in the amalgam of the identical finite
2-groups \(D\) over the common image of \(J\). Folding this amalgam onto \(D\) has a free kernel, by the
action on its Bass--Serre tree. It is residually 2 by the same finite-index argument, giving a finite
2-witness for the word. See Section~\ref{sec:refine} for the finite-index argument.

Form the joint 2-quotient \(Q_j\) using the first \(j\) nonidentity words whenever the syllable tests
above hold at \(j\), all earlier witnesses, and the folded projection to \(V_j\) killing \(t,z\).
Include also \(G\to K\) killing \(a_i,b,c,z_i\). Every word is eventually detected. Every restriction to
\(F_i\) factors through \(V_j\), and the fold retains all of \(V_j\). Thus the kernels \(N_j\) form the
desired normal residual chain with the exact restrictions.
\end{proof}

\section{Two ranks and one homology gradient}\label{sec:costrank}

\subsection{The high chain}
Use Lemma~\ref{lem:secondtower}.

For the high chain use the right Cayley graph of \(Q=Q_j\). Label an \(a_i\)-edge from \(q\) by
\(x_{i,q}\), every other positive edge by 1 and reverse edges by inverses. Impose on those labels the
row relations at every \(q\) separately for each \(i\), with shifts \(u_l(a_i,b)\). This presents a free
product of \(m[Q:V_j]\) copies of \(D(V_j)\), because rows for a given \(i\) stay in individual left
cosets of the image of \(F_i\). Call the group \(D_Q\). All defining relations of \(G\) read 1 from
every start, as the \(w(a_i,b)\) paths read exactly the rows. Thus reading at the identity gives a
homomorphism \(N_j\to D_Q\). Choose paths from the identity to all vertices using just one path to each
\(b\)-cycle and continuing along that cycle. Their labels are constant on each cycle. Closing each
\(a_i\)-arrow by these paths shows that the image of \(N_j\), together with at most
\(|Q|/\mathrm{ord}_Q(b)\) labels, generates \(D_Q\). Grushko's rank formula and
Proposition~\ref{prop:walk} give
\[
 \lim_j \frac{d(N_j)-1}{|Q_j|}\ge m\eta,
\]
since the order of \(b\) tends to infinity. Existence of the limit follows by Schreier monotonicity.

\subsection{The low chain}
For the low chain intersect \(N_j\) with the kernel of height modulo \(2^j\), assigning height 1 to the
\(a_i\), height \(L\) to \(c\), and zero to the remaining letters. In the resulting quotient \(Q\),
retain all \(b,c\)-arrows, spanning trees on the cycles of \(t\), one \(z_i\)-arrow per \(t\)-cycle for
each \(i\), and every \(a_i\)-arrow starting at heights \(0,\ldots,L-2\), taking \(2^j>L\). These arrows
generate the action groupoid of \(G\) on \(Q\). Indeed \(t^M=1\) and \(t\) has order \(M\), so all
\(t\)-arrows are recovered. Commutation gives every \(z_i\)-arrow, hence the path of each \(w(a_i,b)\)
from every source. From height zero its first \(L-1\) occurrences of \(a_i\) are known, and the final
arrow is recovered at every point of height \(L-1\) by bijectivity of the prefix translation. Induction
in height gives every arrow. Closing the nontree arrows along a spanning tree gives generators of the
kernel. Its normalized reduced rank is at most
\[
   2+(m-1)/M + m(L-1)/2^j .
\]

\begin{prop}\label{prop:modtwo}
For any finite 2-quotient \(Q\) of \(G\) in which \(t\) has order \(M\), the kernel \(N\) satisfies
\begin{equation}\label{eq:r3}
b_1(N;\mathbb F_2)=1+(2+(m-1)/M)|Q|.
\end{equation}
\end{prop}
\begin{proof}
Use crossed homomorphisms \(d:G\to E=\mathbb F_2^Q\), \(d(uv)=d(u)+u d(v)\), with \((uf)(q)=f(qu)\),
modulo coboundaries, by Shapiro's lemma. The values on \(b,c\) are free. The possible \(d(t)\) are the
kernel of the norm \(1+\cdots+t^{M-1}\), precisely \((t-1)E\) by disjoint cycles, of dimension
\((1-1/M)|Q|\). Subtract a coboundary to reduce to \(d(t)=0\) for counting continuations, shifting the
already specified values on \(b,c\) accordingly. Then each \(d(z_i)\) is an arbitrary \(t\)-invariant
vector of dimension \(|Q|/M\). In \(d(c)=d(w_i)+w_i d(z_i)\) the coefficient of \(d(a_i)\) is \(\sum_l
u_l(a_i,b)\), a unit in \(\mathbb F_2[Q]\) because \(L\) is odd and the augmentation ideal of a finite
2-group is nilpotent. The latter follows by induction modulo a central involution, whose difference from
1 generates a square-zero ideal. Thus every \(d(a_i)\) is determined uniquely. There are no more
relations. Subtracting \(|Q|-1\) dimensions of coboundaries proves \eqref{eq:r3}.
\end{proof}

By Proposition~\ref{prop:modtwo}, $b_1(N;\mathbb F_2)\le d(N)$ gives the matching lower bound for the
low chain. Along any normal residual 2-chain the order condition holds eventually. Therefore the low
gradient equals \(r_0=2+(m-1)/M\), and the high gradient exceeds \(Rr_0\). Refine both towers to
successive index two by taking successive central involutions inside the appropriate normal subgroup of
each finite 2-quotient and passing to quotients. Schreier monotonicity keeps the limits unchanged.

\section{A treeing and a non-treeable profinite action}\label{sec:actions}

Put $d=L-1$, $H=2dM$ and $r_0=2+(m-1)/M$ as in Section~\ref{sec:costrank}. The construction below uses
right actions. We arrange the $t$-cycles to recover a missing $a_i$-edge from a $w_i$-path, starting
with only a proportion $1/M$ of the $a_i$-edges.

\subsection{The action and graphing}

Use uniform heights modulo \(H\), levels \(n\ge0\) with probabilities \(2^{-n-1}\), and a uniform
independent real coordinate in \([0,1)\). Each \(a_i\) raises the height by one and leaves the other
coordinates fixed. Each \(z_i\) acts trivially. Let \(b\) act by the same irrational rotation on the
last coordinate throughout. All copies of \(w\) act in the same way. Partition starting heights into
\[
 I=[0,2d-L],\qquad U=[2d-L+1,H-L],\qquad P=[H-L+1,H-1].
\]
They have sizes \(d,2d(M-1),d\). Superscript \(+\) adds \(L\) modulo \(H\), indicating ending heights.
Arrange \(t\)-cycles with one point of \(I^+\) at any level and \(M-1\) points of \(U^+\) at level zero,
or one point of \(P^+\) at level \(n\) and \(M-1\) points of \(U^+\) at level \(n+1\). These proportions
are exact by the level probabilities. More explicitly, the union of the $I^+$ levels has mass $d/H$, and
$U^+$ at level zero has mass $(M-1)d/H$. The mass of $U^+$ at level $n+1$ is $(M-1)$ times the mass of
$P^+$ at level $n$. Partition each target into \(M-1\) equal atomless pieces, map the source
measure-preservingly to each and cycle the corresponding points. Define $c$ to act as the common
transformation $w_i z_i$. These formulas satisfy the presentation. Take the diagonal product with a
Bernoulli shift of \(G\) for freeness. The product action is ergodic since the \(b\)-action is ergodic
on each height-level slice (rotation times a mixing shift), and the \(a_i,t\) connect the slices.

Choose a measurable transversal for the finite $t$-orbits and keep a spanning tree on each \(t\)-cycle,
all arrows of \(b,c\), and the \(a_i\)-arrows starting at heights \(0,\ldots,2d-1\). A known
\(w_i\)-arrow gives a \(z_i\)-arrow at the endpoint, and conversely, because \(c=w_i z_i\). Such
\(z_i\)-arrows propagate along \(t\)-cycles. For starts in $I$ the last required height is at most
$(2d-L)+(L-1)=2d-1$. Thus the $w_i$-paths from $I$ are known at all levels, so \(U\) is known at level
zero. In increasing order of the starts in \(U\) each last \(a_i\)-arrow is now recovered, giving every
height at level zero. Hence \(P\) at level zero gives \(U\) at level one, and induction gives all arrows
at every level.

\subsection{Cost and acyclicity}
For one factor the graphing has cost \(1-1/M+2+1/M=3\), which is minimal. Indeed a treeing for the
factor uses the \(a_i,b\)-arrows, trees on \(t\)-cycles and a \(z_i\) edge per cycle. Contracting those
trees gives lines within \(K\times\langle z_i\rangle\), and the free product normal form gives
acyclicity. By Gaboriau's cost theorem, treeings have minimal cost, and a graphing attaining a finite
minimum is a treeing \cite[Proposition 2.23 and Theorem 2.24]{Lect}. Thus each factor graphing is a
treeing extending the common \(J\)-treeing. Contract the common trees. Any reduced cycle involving
several factors would give an alternating product of non-\(J\) syllables in \(J\), impossible by normal
form and freeness. So the union is a treeing of cost \(3+(m-1)/M=1+r_0\).

By Abért and Nikolov \cite[Theorem 1]{AN}, the free action on the inverse limit of the high chain with
uniform measures has cost \(1+r_{\rm high}>1+r_0\). It cannot be treeable, because treeings of two free
actions lift to treeings of their diagonal product with the same respective costs, contrary to equality
of costs of treeings of one relation. For this lifting, on each edge of a graphing use the unique group
element giving that edge, measurably on the free part. Act with the same element on the second
coordinate. Projection is a bijection of the corresponding orbits by freeness, so preserves both the
tree and the domain measures. This proves the asserted change of treeability.

One may take \(m=M+1\) with \(M\) arbitrarily large. All these groups have treeable ergodic actions of
cost four, hence admit free ergodic actions orbit equivalent to free ergodic actions of the single free
group \(F_4\) by Hjorth's theorem \cite[Theorem 2.69]{Lect}. Their high profinite costs are unbounded.

\section{Torsion-free groups and hyperbolicity}\label{sec:geometry}

\begin{proof}[Completion of the proof of Theorem~\ref{th:tree}]

Take \(G^*=\ker(G\to K)\) from Lemma~\ref{lem:secondtower}. It has index \(M\), and every nontrivial
torsion element of \(G\) is conjugate into \(K\) by the amalgam and free product normal forms, so
\(G^*\) is torsion-free. Both unrefined chains lie inside it from the first positive level, hence rank
gradients scale by \(M\). Prepend $G^*$ and refine within $G^*$ by Section~\ref{sec:refine}. For any
subgroup \(N\) normal of 2-power index in \(G^*\), use \(E=\mathbb F_2^{N\backslash G}\) in
\eqref{eq:r3}. The permutation image of \(G\) is a 2-group, since the core of \(N\) in \(G\) is an
intersection of finitely many conjugates normal of 2-power index in \(G^*\). Also \(t\) has cycles of
length \(M\). Therefore exactly the same count, replacing \(|Q|\) by \([G:N]\), proves the asserted
homology statement in \(G^*\).

Restriction of the treeable action to \(G^*\) is treeable by Gaboriau \cite[Théorème IV.4]{Gab}. Its
cost is at most \(1+Mr_0=2M+m\). To see the bound take the \(M\) conjugates by powers of \(t\) of every
non-\(t\) map in the treeing, with translated domains. These generate the restricted relation by reading
a path while keeping track of the running \(t\)-exponent modulo \(M\), which is zero at the end. The
total cost is \(M(2+m/M)\). The high profinite action of \(G^*\) has cost \(1+Mr_{\rm high}\), so again
cannot be treeable.

For hyperbolicity we use another decomposition. Set
\[
 B' = F(b,c,a_1,\ldots,a_m),\qquad
 D=\langle w(a_i,b)^{-1}c:1\le i\le m\rangle.
\]
Then \(G^*\) is the amalgam of \(M\) identical copies of \(B'\) over \(D\). Indeed cyclically permuting
these copies fixes \(D\), and the semidirect product with \(K\) has exactly the presentation of \(G\) by
eliminating all but the first copy and replacing \(w_i^{-1}c\) by \(z_i\).

The finite immersion into the basis rose consisting of parallel paths labeled \(c,w_1,\ldots,w_m\),
based at their common terminal vertex, represents \(D\). It is folded by distinct first and last
letters, and a spanning tree reads the indicated generators as a basis. In particular \(D\) is
quasiconvex, since every prefix of a reduced based loop can be completed by a path of bounded length. It
is malnormal. In the coset cover, obtained by adding trees, a nontrivial intersection at distinct cosets
would give a nonempty cyclically reduced common loop word at distinct vertices after moving both starts
along the canceled initial segment. Such loops stay in the finite core. Every immersed circuit there
traverses a whole \(w_i\) or its inverse, so its cyclic label contains a segment \(a_i b^e a_i\), or its
inverse, for one of the unique separators \(e>1\). This occurs at just one position in the entire core,
including when cyclically reading the circuit, since a positive \(b\)-edge is always interior to some
\(w_i\). Thus the two paths must coincide there, forcing their starts to be equal by covering
uniqueness.

Double \(B'\) successively \(\log_2 M\) times over \(D\). At each step Gitik's combination theorem
\cite[Corollary 5.3]{Gitik} gives hyperbolicity and quasiconvexity of the factors. The subgroup stays
quasiconvex by transitivity and malnormal by reduced alternating normal form, starting the conjugation
of a nonidentity member of \(D\) in the innermost factor. Thus \(G^*\) is hyperbolic and has a malnormal
quasiconvex hierarchy terminating in free groups. It is virtually compact special by Wise's hierarchy
theorem \cite{Wise}. Hyperbolicity and virtual compact specialness pass to \(G\) by finite index.
\end{proof}

\end{document}